\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=5.88in,textheight=9in,centering]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{float}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage[capitalize, noabbrev, nosort]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{example}{Example}
\sharedtheorem{question}{Question}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}
\crefname{example}{Example}{Examples}
\crefname{question}{Question}{Questions}
\setlist[enumerate,1]{label=\textup{(\alph*)}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\cH}{\mathcal{H}}

\usepackage{tikz}
\newcommand{\cM}{\mathcal{M}}

\title{Subelliptic manifolds need not be elliptic}
\author{Ryosuke Adachi}
\email{ryosuke.adc38@gmail.com}
\urladdr{https://orcid.org/0009-0004-2953-4345}
\date{December 27, 2026}
\begin{document}
\begin{abstract}
We show that a subelliptic manifold need not be elliptic, which answers a question of Forstneri\v{c}.
More precisely, for every $n\ge3$ we construct a subelliptic domain in $\mathbb{C}^n$ on which every spray has rank at most one along every fiber.
We also show that the complement of a closed ball in $\mathbb{C}^n$, $n\ge2$, which is an Oka manifold, admits no spray other than the bundle projection.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:introduction}

A complex manifold $X$ is called an \emph{Oka manifold} if maps from Stein manifolds to $X$ satisfy the Oka principle.
In particular, every continuous map from a Stein manifold to an Oka manifold is homotopic to a holomorphic map.
A basic tool for proving this property is the notion of a spray, which Gromov introduced in \cite{Gr89}.
A spray on $X$ moves the points of $X$ holomorphically, where the motion of a point $x$ depends on a parameter in a vector space $E_x$.
The manifold $X$ is called \emph{elliptic} if there is a spray that moves every point in all directions to first order.
Gromov proved that every elliptic manifold is an Oka manifold.

Forstneri\v{c} \cite{Fo02} showed that a single spray is not needed for this conclusion.
He called $X$ \emph{subelliptic} if there are finitely many sprays that together move every point in all directions to first order, and he proved that every subelliptic manifold is an Oka manifold.
By definition, every elliptic manifold is subelliptic.
The converse is known for several classes of manifolds (\cref{subsec:earlier}), and Forstneri\v{c} asked whether it holds in general \cite[Problem~2.29]{Fo13}, \cite[Problem~6.4.18]{Fo17}.
We show that it does not, already for domains in $\C^n$ with $n\ge3$.

\subsection{Results}\label{subsec:results}

\begin{definition}\label{def:spray}
Let $X$ be a complex manifold.
A \emph{spray} on $X$ is a holomorphic map $s\colon E\to X$ on the total space of a holomorphic vector bundle $E\to X$ of finite rank such that $s(0_x)=x$ for all $x\in X$.
We write $s_x\colon E_x\to X$ for its restriction to the fiber over $x$.
Sprays $s_1,\dots,s_k$ on $X$ \emph{dominate jointly} at $x$ if the images of the differentials of $(s_1)_x,\dots,(s_k)_x$ at the zero vectors over $x$ together span $T_xX$. For $k=1$, we say that $s_1$ \emph{dominates} at $x$.
The manifold $X$ is \emph{subelliptic} if finitely many sprays on $X$ dominate jointly at every point, and \emph{elliptic} if one spray does.
\end{definition}

The \emph{rank} of $s_x$ at a vector $\xi\in E_x$ is the rank of the differential $d(s_x)_\xi\colon E_x\to T_{s(\xi)}X$.
For $n\ge3$, let $X_n$ be the complement in $\C^n$ of the sets
\begin{equation}\label{eq:rank-one-domain}
\begin{gathered}
\{x_i=x_j=0\},\qquad 1\le i<j\le n-1,\\
\{x_i=2^{-m^i},\ x_j=2^{-m^j},\ x_n=2^{-m^n}\},\qquad 1\le i<j\le n-1,\quad m\ge2 .
\end{gathered}
\end{equation}
For $n=3$, these are a complex line and a sequence of points that converges to a point of the line.

\begin{theorem}\label{thm:rank-one}
For every $n\ge3$, the domain $X_n\subset\C^n$ is subelliptic, but for every spray $s\colon E\to X_n$ and every $x\in X_n$, the map $s_x$ has rank at most one at every vector of $E_x$.
In particular, $X_n$ is not elliptic.
\end{theorem}

To our knowledge, $X_3$ is the first example of a subelliptic manifold that is not elliptic.
The bound in \cref{thm:rank-one} is as strong as possible, because on a subelliptic manifold of positive dimension some spray has positive rank.
We also determine how many sprays are needed: on $X_3$, four sprays dominate jointly at every point, and three do not (\cref{thm:number}).

Our second result concerns Oka manifolds on which sprays do not move points at all.
The projection $E\to X$ is a spray, which we call the \emph{bundle projection}.

\begin{theorem}\label{thm:rank-zero}
Let $K\subset\C^n$, $n\ge2$, be a compact convex set that is not contained in a complex affine hyperplane.
Then every spray on $\C^n\setminus K$ is the bundle projection.
\end{theorem}

The complement $\C^n\setminus K$ is an Oka manifold by a theorem of Kusakabe \cite[Corollary~1.3]{Ku24}.
\Cref{thm:rank-zero} applies to closed balls, for which Forstneri\v{c} asked whether the complement has a nontrivial spray \cite[Problem~6.3]{Fo06}.
For balls in dimension $n\ge3$, it also follows from known extension theorems (\cref{rem:ball}).
The assumption on $K$ is necessary (\cref{rem:hyperplane}).

\subsection{Method of proof}\label{subsec:method}
The bound for the rank rests on a simple idea: if a spray of rank $k$ misses one point, then it misses a set of dimension $k$.
Let $s$ be a spray of rank $k$ on $\C^n\setminus K$, and suppose for a moment that it extends to a point $q\in K$.
Then $s$ moves the points near $q$ in $k$ directions.
Reversing this motion, we find a family of points $x(v)$ of dimension $k$ from which $s$ reaches $q$.
However, $s$ does not take the value $q$ on $\C^n\setminus K$, so all points $x(v)$ belong to $K$.
In general, neither $s$ nor its bundle extends to $q$.
The main step of the proof is that the Taylor coefficients of $s$ along the fibers, suitably normalized, still extend because $K$ is small or compact, and that this is enough to define $x(v)$ unless $q$ lies in an exceptional analytic set.
Thus a spray of rank $k$ can exist only if $K$ has dimension at least $k$ or is contained in an analytic set (see \cref{thm:rank-bound} for the precise statement).

To find a subelliptic domain that is not elliptic, we therefore remove a small set that is not contained in an analytic set.
For $n=3$, we remove a line and the points $Q_m=(2^{-m},2^{-m^2},2^{-m^3})$, whose coordinates tend to $0$ at such different speeds that no proper analytic set contains them near $0$.
Since the removed set has dimension one, no spray has rank two.
On the other hand, the points $Q_m$ are so sparse that motions in one direction can avoid them.
We move along the orbits of a polynomial flow.
Most orbits do not meet any $Q_m$, and on an orbit through some $Q_m$ we can still use the motions that fix $Q_m$.
In this way, every flow gives a spray of rank one, and finitely many flows in different directions give sprays that dominate jointly.
All directions are therefore available on $X_3$, but no two of them can be combined in one spray.
The case $n>3$ is similar.

\Cref{thm:rank-zero} uses the same family $x(v)$.
If $K$ is a ball and $q$ is a boundary point, then the points $x(v)$ belong to $K$ and pass through $q$, so they are constant by the maximum principle.
Hence even rank one is impossible.

\subsection{Relation to earlier work}\label{subsec:earlier}
\emph{Ellipticity and subellipticity.}
The two notions are known to agree in the following cases.
Every Stein Oka manifold is elliptic by a theorem of Gromov \cite[Remark~3.2.A]{Gr89} (see also \cite[Proposition~5.6.15]{Fo17}), so $X_n$ is not Stein.
Forstneri\v{c} and L\'arusson \cite[Theorem~1.1]{FL26} proved that every projective Oka manifold is elliptic.
More generally, Kusakabe and Matsumura \cite[Theorem~1.1]{KM26} proved that every weakly pseudoconvex Oka manifold with a positive line bundle is elliptic.
For smooth algebraic varieties and algebraic sprays, Kaliman and Zaidenberg \cite[Theorem~0.1]{KZ24} proved that subellipticity implies ellipticity.

\emph{Oka manifolds with few sprays.}
Kusakabe \cite{Ku20} found the first Oka manifolds that are not elliptic, namely complements of certain countable sets in $\C^n$, $n\ge3$, and he showed that they are not even subelliptic.
For the complement of a closed ball in $\C^n$, Andrist and Wold \cite[Theorem~1.6]{AW13} proved that it is not subelliptic if $n\ge3$, and Kusakabe \cite[Corollary~1.5(1)]{Ku26} proved that it is not elliptic if $n\ge2$.
\Cref{thm:rank-zero} shows that it has no spray at all except for the bundle projections.

\emph{The method.}
Andrist, Shcherbina and Wold \cite{ASW16} study sprays on complements of compact sets by extending their bundles, which requires dimension at least three.
Kusakabe \cite[Lemma~3.1]{Ku26} instead normalizes all Taylor coefficients of a dominating spray at the same time.
\Cref{lem:selection} is modeled on his lemma, but it applies to all sprays, and this allows us to bound the rank.
That $X_n$ is not elliptic can also be deduced from his theorem that elliptic domains are meromorphically pseudoconvex \cite[Theorem~1.2]{Ku26}, its consequence for Hartogs figures \cite[Proposition~5.3]{Ku26} and \cref{lem:sequence}.
This argument gives no bound for the rank of sprays that do not dominate.

\subsection{Outline}\label{subsec:outline}
In \cref{sec:selection}, we prove the selection lemma, which describes all Taylor coefficients of a spray by algebraic functions over the field of meromorphic functions.
\Cref{sec:inverse,sec:small-holes} contain the two bounds for the rank, and \cref{sec:small-holes} also contains the proof of \cref{thm:rank-zero}.
The sprays on $X_n$ are constructed in \cref{sec:flows}.
In \cref{sec:lower-bounds}, we complete the proof of \cref{thm:rank-one} and study the number of sprays.
\Cref{sec:questions} lists two questions.

\subsection{Notation}\label{subsec:notation}
Complex manifolds are second countable.
An analytic subset of a complex manifold is closed, and a hypersurface is an analytic subset of pure codimension one, possibly empty.
We write $\cM(X)$ for the field of meromorphic functions on a connected complex manifold $X$.
The poles of a meromorphic function include its points of indeterminacy.
A bar denotes the topological closure.

\subsection*{AI disclosure}
The proofs of the main results were found with GPT-6.3 Astra.
The text, the comparison with the literature and the review of the manuscript were produced with GPT-6.3 Astra, Claude Fable~5.2 and Claude Opus~5.6.
The author directed the research and the revision of the manuscript, and chose the problem and the standards for publication.
The author is responsible for the submission.

\section{Selection of Taylor coefficients}\label{sec:selection}
The Taylor coefficients of a spray along the fibers depend on the choice of frames.
This section replaces them, all orders at once, by algebraic functions over the field of meromorphic functions on $X$.
Such functions can be extended over removed sets, while a bundle need not extend.

A \emph{fiber polynomial} on a holomorphic vector bundle $F\to X$ is a holomorphic function on $F$ whose restrictions to the fibers are polynomials of bounded degree.

\begin{lemma}[Selection]\label{lem:selection}
Let $F\to X$ be a holomorphic vector bundle over a connected complex manifold, and let $p_1,p_2,\dots$ be fiber polynomials on $F$.
Let $V_1,V_2,\dots$ be connected open sets that cover $X$ and over which $F$ is trivial.
For each $i$, let finitely many fiber polynomials on $F|_{V_i}$, none of them identically zero, be given.
There are a monic separable polynomial $R$ over $\cM(X)$ of degree $\delta\ge1$ and polynomials $b_1,b_2,\dots$ over $\cM(X)$ of degree less than $\delta$ with the following properties.
\begin{enumerate}
\item\label{it:sel-field} For every $i$ and every root $\lambda$ of $R$ in an algebraic closure of $\cM(V_i)$, there is a vector $g$ of $F|_{V_i}$ with coordinates in this closure such that $p_j(g)=b_j(\lambda)$ for all $j$ and the polynomials given on $F|_{V_i}$ do not vanish at $g$. Outside a proper analytic subset of $V_i$, the coefficients of $R$ and of all $b_j$ are holomorphic, the roots of $R$ are simple, and for a suitable choice of one such vector $g$ for each root, near every point the roots and the coordinates of these vectors are represented by holomorphic functions, that is, by their images under a homomorphism over $\cM(V_i)$ from the field that they generate to the field of germs of meromorphic functions.
\item\label{it:sel-points} Let $P$ be the union of a given hypersurface of $X$ and the poles of the reciprocal of the discriminant of $R$ and of all coefficients of $R,b_1,b_2,\dots$. Then $P$ is a hypersurface. For $x\in X\setminus P$, the roots of $R$ at $x$ and the numbers $b_j(x,\lambda)$ are obtained by evaluating the coefficients at $x$. Let $\Sigma$ be the closure of the union of $P$ and the set of all $x\in X\setminus P$ such that, for some root $\lambda$ of $R$ at $x$, no $g\in F_x$ satisfies $p_j(g)=b_j(x,\lambda)$ for all $j$. Then $\Sigma$ is a proper analytic subset of $X$.
\end{enumerate}
\end{lemma}

A simultaneous choice of splittings for the Taylor coefficients of a dominating spray is due to Kusakabe \cite[Lemma~3.1]{Ku26}.
\Cref{lem:selection} needs no domination, and in \ref{it:sel-points} the exceptional set is analytic although there are infinitely many equations of unbounded degree.

The proof combines a statement on field extensions, which gives \ref{it:sel-field}, and a reduction to finitely many equations, which gives \ref{it:sel-points}.
We state these two parts as separate lemmas.

\begin{lemma}\label{lem:field}
Let $k\subset k'$ be fields, let $g=(g_1,\dots,g_r)$ be indeterminates over $k'$, and let $L\subset k'(g)$ be a field that contains $k$.
Suppose that elements of $L$ that are linearly independent over $k$ are linearly independent over $k'$.
Let $T$ be a transcendence basis of $L$ over $k$.
Then $T$ is algebraically independent over $k'$.
Moreover, if $U\subset\{g_1,\dots,g_r\}$ is a set disjoint from $T$ such that $T\cup U$ is a transcendence basis of $k'(g)$ over $k'$, then elements of $L$ that are linearly independent over $k(T)$ are linearly independent over $k'(T,U)$.
In particular, $L$ has finite degree over $k(T)$.
\end{lemma}

\begin{proof}
The monomials in $T$ are linearly independent over $k$, and hence over $k'$, so $T$ is algebraically independent over $k'$.
Let $l_1,\dots,l_e\in L$ be linearly independent over $k(T)$.
Consider first a linear relation between them over $k'(T)$.
We may assume that its coefficients are polynomials in $T$.
The products of the $l_a$ with distinct monomials in $T$ are linearly independent over $k$, and hence over $k'$, so the relation is trivial.
In a relation over $k'(T,U)$, we may assume that the coefficients are polynomials in $U$ over $k'(T)$.
The field generated by $k'$ and $L$ is algebraic over $k'(T)$, so $U$ is algebraically independent over it.
Hence the coefficient of each monomial in $U$ gives a relation over $k'(T)$, which is trivial.

A set $U$ as in the statement exists, because $T$ is algebraically independent over $k'$ and $g_1,\dots,g_r$ generate $k'(g)$.
Hence the degree of $L$ over $k(T)$ is at most the degree of $k'(g)$ over $k'(T,U)$.
The latter is finite, because $k'(g)$ is finitely generated and algebraic over $k'(T,U)$.
\end{proof}

\begin{lemma}\label{lem:finite-test}
Let $F\to X$ be a holomorphic vector bundle over a connected complex manifold, and let $p_1,p_2,\dots$ be fiber polynomials on $F$.
Let $R$ be a monic polynomial over $\cM(X)$, let $b_1,b_2,\dots$ be polynomials over $\cM(X)$, and let $P$ be a hypersurface of $X$ that contains the poles of all coefficients of $R,b_1,b_2,\dots$.
Let $\Sigma_0$ be the set of all $x\in X\setminus P$ such that, for some root $\lambda$ of $R$ at $x$, no $g\in F_x$ satisfies $p_j(g)=b_j(x,\lambda)$ for all $j$.
Then the closure of $P\cup\Sigma_0$ is an analytic subset of $X$.
\end{lemma}

\begin{proof}
We first show that, near every point of $X$, finitely many of the equations suffice.
Let $x_0\in X$, and let $O$ be a coordinate polydisc around $x_0$, relatively compact in an open set over which $F$ is trivial, on a neighborhood of whose closure $P$ is the zero set of a holomorphic function $t$.
By compactness, for each coefficient of $R,b_1,b_2,\dots$ some power of $t$ makes it holomorphic on $O$.
Let $g=(g_1,\dots,g_r)$ be the coordinates of vectors of $F$ in a frame over $O$.
Multiply the equations $R(x,\lambda)=0$ and $p_j(x,g)-b_j(x,\lambda)=0$ by such powers of $t$, one for each equation.
We obtain functions $f_0,f_1,\dots$ on $O\times\C^{r+1}$ that are polynomials in $(g,\lambda)$ with holomorphic coefficients.
Choose $d_j\ge1$ not less than the degree of $f_j$, and set $\widehat f_j(x,u,g,\lambda)=u^{d_j}f_j(x,g/u,\lambda/u)$.
These functions are homogeneous of degree $d_j$ in $(u,g,\lambda)\in\C^{r+2}$ and vanish at $(x_0,0)$.
The ring of germs of holomorphic functions at $(x_0,0)$ is Noetherian.
Hence there is $m$ such that $\widehat f_0,\dots,\widehat f_m$ generate the same ideal of germs as the whole sequence.
Let $A$ be the common zero set of $\widehat f_0,\dots,\widehat f_m$ in $O\times\C^{r+2}$.
Choose a neighborhood of $(x_0,0)$ that meets only those irreducible components of $A$ that contain $(x_0,0)$.
Every $\widehat f_j$ vanishes on $A$ near $(x_0,0)$, and hence on each of these components by the identity theorem.
By homogeneity, there is a neighborhood $O'\subset O$ of $x_0$ such that for $x\in O'$ every common zero $(u,g,\lambda)\in\C^{r+2}$ of $\widehat f_0,\dots,\widehat f_m$ is a zero of all $\widehat f_j$.
With $u=1$, we see that $f_0,\dots,f_m$ have the same common zeros on $O'\times\C^{r+1}$ as the whole sequence.

Let $\alpha(x)$ be the vector of all coefficients of $f_0,\dots,f_m$ as polynomials in $(g,\lambda)$.
It is a holomorphic function of $x\in O'$ with values in a finite-dimensional complex vector space.
Consider polynomials of the same degrees with arbitrary coefficients in this space.
By Chevalley's theorem, applied twice, the vectors for which some zero $\lambda$ of the first polynomial admits no $g$ that solves the other $m$ equations form a constructible set.
Hence $\Sigma_0\cap O'$ is the preimage of this set under $\alpha$ without the points of $P$, and it is a finite union of differences $A_1\setminus A_2$ of analytic subsets of $O'$.
The closure of $A_1\setminus A_2$ in $O'$ is the union of the irreducible components of $A_1$ that are not contained in $A_2$, so it is analytic.
It follows that the closure of $P\cup\Sigma_0$ is analytic in $O'$.
\end{proof}

\begin{proof}[Proof of \cref{lem:selection}]
The idea is to describe all $p_j$ by one finite extension of a countable field that does not depend on $i$, and then to give the free variables generic constant values.

\emph{A common field.}
Fix a frame of $F$ over each $V_i$, and let $r$ be the rank of $F$.
Then vectors of $F|_{V_i}$ have coordinates $g=(g_1,\dots,g_r)$, and $p_j$ is a polynomial in $g$ over $\cM(V_i)$.
Take a finite list of monomials in $p_1,p_2,\dots$.
The dimension of its span over $\cM(V_i)$ is the generic rank of a matrix of holomorphic functions.
It is unchanged if $V_i$ is replaced by a nonempty open subset or if the frame is changed.
Since $X$ is connected, a sublist that is a basis of the span for one $i$ is a basis for every $i$.
The coefficients that express the list in this basis are unique, so they agree on overlaps and belong to $\cM(X)$.

Let $k\subset\cM(X)$ be the field generated over $\mathbb Q$ by these coefficients for all finite lists and all such bases.
Let $k_i\subset\cM(V_i)$ be the field generated over $k$ by the coefficients of all $p_j$ and of the polynomials given on $F|_{V_i}$.
These fields are countable.
The linear relations over $k$ between monomials in the $p_j$ are the same for all $i$.
Hence the subfields $k(p_1,p_2,\dots)$ of $k_i(g)$ are identified with one field $L$.
Elements of $L$ that are linearly independent over $k$ are linearly independent over $k_i$.
Indeed, after multiplication by a common denominator, finitely many elements of $L$ are combinations over $k$ of a finite list of monomials that is linearly independent over $\cM(V_i)$, and the rank of the matrix of these combinations is the same over $k$ and over $k_i$.

\emph{Generic constants.}
Choose a transcendence basis $T$ of $L$ over $k$ among the $p_j$.
By \cref{lem:field} with $k'=k_i$, the set $T$ is algebraically independent over every $k_i$, so it has at most $r$ elements.
For each $i$, choose a set $U_i$ of coordinates of $g$, disjoint from $T$, such that $T\cup U_i$ is a transcendence basis of $k_i(g)$ over $k_i$.
Only countably many complex numbers are algebraic over a given countable subfield of $\cM(V_i)$.
Hence we can choose $c_1,\dots,c_r\in\C$ one after another such that they are algebraically independent over $k_i$ for every $i$.
Let $\zeta$ be a primitive element of $L$ over $k(T)$, and let $\delta$ be its degree.
By \cref{lem:field}, the powers $1,\zeta,\dots,\zeta^{\delta-1}$ are linearly independent over $k_i(T,U_i)$, so the minimal polynomial of $\zeta$ over $k(T)$ is irreducible over $k_i(T,U_i)$ for every $i$.

Substitute the first of the constants $c_1,\dots,c_r$ for the elements of $T$.
This is an embedding of $k(T)$ into $\cM(X)$.
It sends the minimal polynomial of $\zeta$ to a monic separable polynomial $R$ of degree $\delta$, and the expression of $p_j$ as a polynomial in $\zeta$ of degree less than $\delta$ to a polynomial $b_j$.

Let $\lambda$ be a root of $R$ in an algebraic closure of $\cM(V_i)$.
Send the elements of $U_i$ to the remaining constants.
The resulting embedding of $k_i(T,U_i)$ into $\cM(V_i)$ extends to the field generated by $k_i(T,U_i)$ and $L$ by $\zeta\mapsto\lambda$, because the minimal polynomial of $\zeta$ is irreducible over this field, and then to $k_i(g)$ with values in the algebraic closure.
The images of $g_1,\dots,g_r$ are the coordinates of a vector with $p_j(g)=b_j(\lambda)$ for all $j$.
The given polynomials are nonzero elements of $k_i(g)$, so they do not vanish at this vector.

\emph{Holomorphic choices.}
Fix $i$.
The roots $\lambda$ of $R$, the coordinates of one vector $g$ as above for each root, and the reciprocals of the values of the given polynomials at these vectors generate a finite extension of $\cM(V_i)$.
Let $\omega$ be a primitive element, let $Q$ be its minimal polynomial, and express the generators as polynomials in $\omega$ over $\cM(V_i)$.
Let $P_i\subset V_i$ be the union of the poles of the coefficients of $R$, $Q$ and these expressions and of the reciprocals of the discriminants of $R$ and $Q$.
It is a hypersurface of $V_i$.
Near a point outside $P_i$, the polynomial $Q$ has a holomorphic root.
Substituting it for $\omega$ makes the generators holomorphic and preserves all identities between them.
The roots of $R$ are then distinct at every point.
The value of $b_j$ at each of them is the holomorphic function $p_j(g)$, so the coefficients of $b_j$ are holomorphic by interpolation.
This proves \ref{it:sel-field} with the analytic subset $P_i$.

\emph{The exceptional set.}
We turn to \ref{it:sel-points}.
On $V_i$, all poles in the definition of $P$ lie in $P_i$.
Near a given point, they are therefore unions of some of the finitely many irreducible components of $P_i$.
Hence $P$ is a hypersurface.
By \cref{lem:finite-test}, the set $\Sigma$ is analytic.
By \ref{it:sel-field}, the set $\Sigma\cap V_i$ is contained in $P\cup P_i$, so $\Sigma$ is a proper subset of $X$.
\end{proof}
\section{Inversion in the center and the rank}\label{sec:inverse}
In this section, we bound the rank of sprays on the complement of a set that is covered by countably many analytic sets of small dimension.

\begin{theorem}\label{thm:rank-bound}
Let $Y$ be a connected complex manifold of dimension $n\ge2$, let $0\le h\le n-2$, and let $K\subset Y$ be a closed set that is contained in a countable union of analytic sets of dimension at most $h$, each closed in some open subset of $Y$.
Let $s$ be a spray on $Y\setminus K$ such that some $s_x$ has rank greater than $h$ at some vector.
Then every point of $Y$ has a neighborhood $U$ such that $K\cap U$ is contained in a nowhere dense analytic subset of $U$.
If, moreover, $Y$ is Stein, then $K$ is contained in a nowhere dense analytic subset of $Y$.
\end{theorem}

The bound $h$ is sharp for every $0\le h\le n-2$ in the sense that rank $h$ does not suffice for the conclusion (\cref{cor:products}).
We first replace a spray $s$ by a map $G(x,v)$ whose Taylor coefficients in $v$ are meromorphic on the base and may extend to removed points.
At a removed point $q$ we then solve $G(x,v)=q$ for the center $x$.
The solutions cannot lie in the part of $X$ on which $G$ is given by $s$, because $q$ is not a value of $s$.

\subsection{Bounds near analytic sets}\label{subsec:bounds}
The following consequence of the maximum principle is used three times.

\begin{lemma}\label{lem:discs}
Let $A$ be a nowhere dense analytic subset of a complex manifold $O$, let $f_1,f_2,\dots$ be holomorphic functions on $O$, and let $m_1,m_2,\dots$ be positive integers.
Suppose that every point of $O\setminus A$ has a neighborhood on which $\lvert f_j\rvert\le C^{m_j}$ for all $j$, with a constant $C$.
Then every point of $O$ has such a neighborhood.
\end{lemma}

\begin{proof}
Let $y\in A$.
In local coordinates, choose a complex line through $y$ that is not contained in $A$ near $y$, and in it a closed disc with center $y$ whose boundary does not meet $A$.
The bounds hold with one constant on a neighborhood of this boundary.
By the maximum principle on the disc and its small translates, they hold near $y$.
\end{proof}

\subsection{Inverse centers}\label{subsec:inverse}
The point $x$ is called the \emph{center} of the map $s_x$, and we study which centers belong to a prescribed value.
Let $X$ be a connected open subset of a complex manifold $Y$ of dimension $n$, and let $s\colon E\to X$ be a spray on a bundle of rank $r$.
Let $W\subset Y$ be an open set for which $X_0=X\cap W$ is nonempty and connected, and let $\pi\colon W\to\C^n$ be a holomorphic map that is locally biholomorphic at some point of $X_0$.
For $x\in X_0$ and a linear map $g\colon\C^r\to E_x$, consider the Taylor expansion at $v=0$ of
\begin{equation}\label{eq:taylor}
\pi(s_x(gv))-\pi(x),\qquad v\in\C^r.
\end{equation}
Let $p_1,p_2,\dots$ be the coefficients of all monomials in $v$ in all components of \eqref{eq:taylor}, and let $m_j\ge1$ be the degree of the monomial that belongs to $p_j$.
Then $p_j$ is a fiber polynomial on the bundle $\operatorname{Hom}(\C^r,E)$ over $X_0$, homogeneous of degree $m_j$ on the fibers.

\begin{lemma}\label{lem:inverse}
With $s\colon E\to X$, $W$, $X_0$, $\pi$, $p_j$ and $m_j$ as above, suppose that some $s_x$ has rank at least $k\ge1$ at some vector.
There are a monic separable polynomial $R$ over $\cM(X_0)$ of degree $\delta\ge1$, polynomials $b_j=\sum_{l<\delta}b_{j,l}\lambda^l$ over $\cM(X_0)$, a nonzero function $\kappa\in\cM(X_0)$, a hypersurface $P$ of $X_0$ and a proper analytic subset $\Sigma\supset P$ of $X_0$ with the following properties.
The coefficients of $R$ and of all $b_j$, the reciprocal of the discriminant of $R$, and $1/\kappa$ are holomorphic on $X_0\setminus P$.
We call these functions the \emph{data}.
\begin{enumerate}
\item\label{it:inv-bounds} Every point of $X_0\setminus P$ has a neighborhood on which $\lvert b_{j,l}\rvert\le C^{m_j}$ for all $j,l$, with a constant $C$.
\item\label{it:inv-poles} For every irreducible hypersurface $Z$ of $X_0$ there is an integer $N$ such that the pole order of $b_{j,l}$ along $Z$ is at most $Nm_j$ for all $j,l$.
\item\label{it:inv-map} Let $U\subset W$ be a connected open set that meets $X_0$ and to which the data extend meromorphically from all of $U\cap X_0$. Let $q\in U\setminus X$ be a point at which $\pi$ is locally biholomorphic and near which the extended data are holomorphic and satisfy bounds as in \ref{it:inv-bounds}. Let $\lambda(x)$ be a holomorphic root of $R$ near $q$, and let $\pi(G(x,v))$ be the power series in $v$ with the constant term $\pi(x)$ and the coefficients $b_j(x,\lambda(x))$ in place of $p_j$. This defines a holomorphic map $G$ from a neighborhood of $(q,0)$ in $U\times\C^r$ to $W$ with $G(x,0)=x$. There is a neighborhood of $0$ in $\C^r$ such that for every $x\in X_0\setminus\Sigma$ near $q$ there is a linear map $g\colon\C^r\to E_x$ with $G(x,v)=s_x(gv)$ for all $v$ in this neighborhood. The solution $x(v)$ of
\begin{equation}\label{eq:inverse}
G(x(v),v)=q,\qquad x(0)=q,
\end{equation}
lies in $(W\setminus X)\cup\Sigma$, and its differential has rank at least $k$ at points $v$ arbitrarily close to $0$.
\item\label{it:inv-rows} Suppose that the differentials at $0_x$ of $k$ fixed components of $\pi\circ s_x$ are linearly independent for some $x\in X_0$. Then the data can be chosen such that, for the maps $G$ in \ref{it:inv-map}, the differentials of the same components of $v\mapsto\pi(G(q,v))$ are linearly independent at $v=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
The data are the values of \cref{lem:selection} for the Taylor coefficients of $s$, and $\kappa$ controls one coefficient of a $k\times k$ minor of the derivative.

\emph{Choice of the data.}
The vectors at which the rank is less than $k$ form an analytic subset of the connected manifold $E$, and it is not all of $E$.
Hence it has no interior points, and it does not contain $E_x$ for all $x$ in a nonempty open set.
Choose $x\in X_0$ such that $\pi$ is locally biholomorphic at $x$ and $E_x$ is not contained in it.
Then $s_x$ has rank at least $k$ at vectors arbitrarily close to $0_x$, in particular in a ball around $0_x$ on which $\pi\circ s_x$ is defined.
Fix $k$ components of $\pi$ whose differentials along $s_x$ are linearly independent at such a vector.
In \ref{it:inv-rows}, take the given components.
Consider the $k\times k$ minors of the derivative of \eqref{eq:taylor} in $v$ that belong to these components.
Their Taylor coefficients in $v$ are polynomials with constant coefficients in finitely many $p_j$, and they are not all identically zero, because for invertible $g$ one of the minors is a nonzero power series in $v$ at the chosen $x$.
Let $\nu$ be the least order in $v$ for which one of them is not identically zero, and let $H$ be such a coefficient of order $\nu$.
In \ref{it:inv-rows}, we have $\nu=0$.

Let $V_1,V_2,\dots$ be connected open sets that cover $X_0$ and over which $E$ is trivial.
Since $X_0$ is connected, $H$ is not identically zero over any $V_i$.
Apply \cref{lem:selection} to the bundle $\operatorname{Hom}(\C^r,E)$ over $X_0$ and the sequence $(p_j)$, with the polynomial $H$ given over each $V_i$.
We obtain $R$ and $b_j$.
Write $H(b(\lambda))$ for the value obtained from $H$ by substituting $b_j(\lambda)$ for $p_j$, and set
\[
\kappa=\prod_{R(\lambda)=0}H(b(\lambda)).
\]
This is a symmetric expression in the roots, so $\kappa\in\cM(X_0)$, and it is nonzero because $H(b(\lambda))$ is the value of $H$ at a vector given by \cref{lem:selection}\ref{it:sel-field}.
Let $P$ and $\Sigma$ be the sets of \cref{lem:selection}\ref{it:sel-points}, where the given hypersurface consists of the poles of $1/\kappa$.

\ref{it:inv-bounds}
By \cref{lem:selection}\ref{it:sel-field}, there is a proper analytic subset $S_i$ of $V_i$ such that near every point of $V_i\setminus S_i$ the roots $\lambda$ of $R$ are distinct holomorphic functions with holomorphic $g_\lambda$ that satisfy $p_j(g_\lambda)=b_j(\lambda)$.
On a compact neighborhood, the maps $v\mapsto\pi(s_x(g_\lambda v))$ are uniformly bounded for small $\lvert v\rvert$, so Cauchy's estimates give $\lvert b_j(\lambda)\rvert\le C^{m_j}$.
Interpolation at the roots gives the bounds for $b_{j,l}$.
By \cref{lem:discs} on $V_i\setminus P$, they hold near all points of $V_i\setminus P$.

\ref{it:inv-poles}
Choose $i$ such that $V_i$ meets $Z$.
The coordinates of the vectors $g_\lambda$ and the entries of the inverse of the Vandermonde matrix of the roots are finitely many algebraic elements over $\cM(V_i)$.
Consider a point of $Z\cap V_i$ that does not lie on the other irreducible components of $S_i$ or of the polar sets of the coefficients of their monic minimal polynomials, and let $t=0$ be a local equation of $Z$ there.
Near this point and outside $\{t=0\}$, these coefficients have no poles, and by \cref{lem:selection}\ref{it:sel-field} the elements are represented by holomorphic functions with the same minimal polynomials.
The bound for the roots of a monic polynomial by its coefficients shows that these functions are $O(\lvert t\rvert^{-N_0})$ for some integer $N_0\ge1$.
Since $p_j$ is homogeneous of degree $m_j$ in $g$, interpolation gives $b_{j,l}=O(\lvert t\rvert^{-N_0(m_j+1)})$ for each $j$.
Hence $N=2N_0$ has the required property, since the pole order is constant along $Z$.

\ref{it:inv-map}
Near $q$, the discriminant of $R$ has no zeros, because its reciprocal is holomorphic.
Hence $R$ has a holomorphic root $\lambda(x)$ near $q$.
We also have $\kappa(q)\ne0$, because $1/\kappa$ is holomorphic near $q$.
The number of indices $j$ with $m_j=m$ grows polynomially in $m$, so by the bounds the power series in \ref{it:inv-map} converges for $(x,v)$ near $(q,0)$.
Since $\pi$ is biholomorphic near $q$, this defines $G$, and $G(x,0)=x$.
Let $x\in X_0\setminus\Sigma$ be close to $q$.
By the definition of $\Sigma$, there is $g$ with $p_j(x,g)=b_j(x,\lambda(x))$ for all $j$.
Then $\pi(G(x,v))$ and $\pi(s_x(gv))$ have the same expansion, and $G(x,v)=s_x(gv)$ for $v$ near $0$ because $\pi$ is injective near $q$.
Since $s_x$ is defined on all of $E_x$, this identity holds for all $v$ in a ball that does not depend on $x$.

We have $\partial_xG(q,0)=\mathrm{id}$, so \eqref{eq:inverse} has a unique holomorphic solution near $v=0$.
If $x(v)\in X_0\setminus\Sigma$, then $q=G(x(v),v)$ is a value of $s$, which contradicts $q\notin X$.
Hence $x(v)\in(W\setminus X)\cup\Sigma$.

For the rank, consider the minor of $\partial_v(\pi\circ G)$ to which $H$ belongs.
A Taylor coefficient of order less than $\nu$ of this minor is obtained by substituting $b_j(\lambda)$ into a polynomial in the $p_j$ that vanishes identically.
By \cref{lem:selection}\ref{it:sel-field}, the result is zero for every root of $R$ over every $V_i$, so it is divisible by $R$ and vanishes identically on $U$.
Therefore, substituting $x=x(v)$ into the minor does not change its homogeneous part of order $\nu$ at $v=0$, which is its part of order $\nu$ at $x=q$.
This part is nonzero, since one of its coefficients is $H(b(\lambda(q)))$, a factor of $\kappa(q)\ne0$.
Hence $\partial_vG(x(v),v)$ has rank at least $k$ at points $v$ arbitrarily close to $0$, and so has
\[
dx(v)=-(\partial_xG)^{-1}\,\partial_vG,
\]
evaluated at $(x(v),v)$.

\ref{it:inv-rows}
Here $\nu=0$, so the minor of $\partial_v(\pi\circ G)$ is nonzero at $(q,0)$.
\end{proof}

\subsection{Removal of small sets}\label{subsec:removal}
To extend the data over $K$, we use that a set covered by countably many analytic sets lies locally, near some of its points, in a single one of them.

\begin{lemma}\label{lem:removal}
Let $Y$ be a connected complex manifold of dimension $n$, let $0\le h\le n-2$, and let $K\subset Y$ be a closed set that is contained in a countable union of analytic sets of dimension at most $h$, each closed in some open subset of $Y$.
\begin{enumerate}
\item\label{it:rem-baire} For every nonempty closed subset $K'$ of $K$ there is an open set $O\subset Y$ such that $O\cap K'$ is nonempty and contained in an analytic subset of $O$ of dimension at most $h$.
\item\label{it:rem-connected} The set $Y\setminus K$ is connected and dense in $Y$.
\item\label{it:rem-functions} Holomorphic functions on $Y\setminus K$ extend to holomorphic functions on $Y$. If $f_1,f_2,\dots$ are such functions and $m_1,m_2,\dots$ are positive integers such that every point of $Y\setminus K$ has a neighborhood on which $\lvert f_j\rvert\le C^{m_j}$ for all $j$, with a constant $C$, then the extensions have this property at every point of $Y$.
\item\label{it:rem-sets} The closure in $Y$ of an analytic subset of $Y\setminus K$ of pure dimension $e>h$ is an analytic subset of $Y$ of pure dimension $e$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:rem-baire}
Let $A_1,A_2,\dots$ be the analytic sets, with $A_i$ closed in the open set $O_i$, and exhaust each $O_i$ by countably many compact sets $L_{i,l}$.
The closed sets $K'\cap A_i\cap L_{i,l}$ cover the locally compact space $K'$.
By Baire's theorem, one of them contains a nonempty set of the form $O\cap K'$ with $O$ open in $Y$, and we may replace $O$ by $O\cap O_i$.

\ref{it:rem-connected}
By passing to singular loci successively, we see that $K$ is contained in a countable union of real submanifolds of dimension at most $2n-4$.
Hence $K$ has measure zero in every chart, and its complement is dense.
Let $D$ be a coordinate ball, and let $y_1,y_2\in D\setminus K$.
The points $y\in D$ for which the segment from $y_1$ to $y$ meets $K$ lie in the images of the maps $(a,\tau)\mapsto y_1+\tau(a-y_1)$, where $\tau\ge1$ and $a$ runs through one of the submanifolds.
These images have measure zero.
The same holds for $y_2$, so some $y\in D$ is joined to $y_1$ and $y_2$ by segments in $D\setminus K$.
Thus $D\setminus K$ is connected for every coordinate ball $D$, and $Y\setminus K$ is connected because $Y$ is.

\ref{it:rem-functions}
Local extensions agree by density.
Hence there is a largest open set to which a given function extends.
If its complement $K'\subset K$ were nonempty, then \ref{it:rem-baire} and the extension of holomorphic functions over analytic sets of codimension at least two would give a larger one.
For the bounds, let $K'$ be the closed set of points near which they fail for every $C$.
If it were nonempty, then we could take $O$ as in \ref{it:rem-baire} and an analytic subset $A$ of $O$ of dimension at most $h$ that contains $O\cap K'$.
By \cref{lem:discs}, the bounds would hold near every point of $O$, which is a contradiction.

\ref{it:rem-sets}
Let $B$ be the analytic subset, and let $K'$ be the closed set of points of $Y$ near which the closure $\overline B$ is not analytic of pure dimension $e$.
It is contained in $K$.
Suppose that it is nonempty, and let $O$ and $A$ be as in the proof of \ref{it:rem-functions}.
Then $\overline B\cap(O\setminus A)$ is analytic of pure dimension $e$ in $O\setminus A$.
By the theorem of Remmert and Stein, its closure in $O$ is analytic of pure dimension $e$.
This closure is $\overline B\cap O$, because $\dim A<e$ and so $B\setminus A$ is dense in $B\cap O$.
This contradicts the choice of $K'$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:rank-bound}}{Theorem 3.1}}\label{subsec:proof-rank}
The set $X=Y\setminus K$ is connected by \cref{lem:removal}\ref{it:rem-connected}.
Suppose that some $s_x$ has rank greater than $h$ at some vector.

It suffices to consider neighborhoods of points of $K$.
Let $W$ be a coordinate ball around such a point, and let $\pi$ be the coordinate map.
If $Y$ is Stein, we also consider $W=Y$ and a map $\pi$ given by $n$ holomorphic functions on $Y$ that form coordinates near some point of $X$.
In both cases, $X_0=W\setminus K$ is connected.
Apply \cref{lem:inverse} with $k=h+1$.
Let $\Sigma'\subset W$ be the union of the set where $\pi$ is not locally biholomorphic and the closure in $W$ of all irreducible components of $\Sigma$ of dimension greater than $h$.
By \cref{lem:removal}\ref{it:rem-sets}, applied to the components of each dimension separately, $\Sigma'$ is a proper analytic subset of $W$.
It contains $P$, because $P$ has pure dimension $n-1>h$.

We claim that $K\cap W\subset\Sigma'$, which proves the assertion, because $\Sigma'$ is nowhere dense.
Suppose that there is $q\in K\cap W\setminus\Sigma'$.
The set $U=W\setminus\Sigma'$ is connected.
The data are holomorphic on $U\setminus K$, and by \cref{lem:removal}\ref{it:rem-functions} they extend to $U$ with the bounds of \cref{lem:inverse}\ref{it:inv-bounds}.
Hence \cref{lem:inverse}\ref{it:inv-map} gives solutions $x(v)$ near $q$ that lie in $K\cup\Sigma$ and outside $\Sigma'$.
They lie in the union of $K$ and the components of $\Sigma$ of dimension at most $h$, which is covered by countably many analytic sets of dimension at most $h$, each closed in some open set.
The differential of $x(v)$ has rank at least $h+1$ at points arbitrarily close to $0$, and near such a point of maximal rank the image contains a complex submanifold of dimension $h+1$.
By Baire's theorem, countably many analytic sets of dimension at most $h$ do not cover it.
This contradiction proves the claim.
\qed
\section{Compact and countable removed sets}\label{sec:small-holes}
In this section, we treat compact removed sets and prove \cref{thm:rank-zero}.

\begin{theorem}\label{thm:compact-bound}
Let $Y$ be a connected Stein manifold of dimension $n\ge2$, and let $K\subset Y$ be a compact set such that $X=Y\setminus K$ is connected.
If there is a spray $s$ on $X$ such that some $s_x$ is not constant, then $K$ is contained in a countable union of analytic sets of dimension at most $n-1$, each closed in some open subset of $Y$.
\end{theorem}

For the proof, the data of \cref{lem:inverse} extend by the theorem of Hartogs, and a strictly plurisubharmonic function has a maximum on the part of $K$ that is not covered by analytic sets.

\subsection{Proof of \texorpdfstring{\cref{thm:compact-bound}}{Theorem 4.1}}\label{subsec:proof-compact}
Suppose that some $s_x$ is not constant.
Then it has rank at least one at some vector.
Apply \cref{lem:inverse} with $W=Y$, $X_0=X$, $k=1$ and a map $\pi$ given by $n$ holomorphic functions on $Y$ that form coordinates near some point of $X$.

\emph{Extension of the data.}
Since $X$ is a domain in a Stein manifold, every meromorphic function on $X$ is a quotient of two holomorphic functions on $X$ \cite[Proposition~1]{KS67}.
By the theorem of Hartogs, these functions extend to $Y$, since $K$ is compact, $n\ge2$ and $X$ is connected (see \cite[Theorem~4.1(i)]{ASW16}).
Hence all data extend meromorphically to $Y$.
Let $U$ be a connected relatively compact open subset of $Y$ that contains $K$.
Its boundary is contained in $X$.

Consider the irreducible hypersurfaces of $Y$ along which some of the extended data have poles and that meet $\overline U$.
Each of them meets $\partial U$.
Otherwise it would be contained in $U$ and therefore compact, but a Stein manifold contains no compact analytic subset of positive dimension.
On $X$ these hypersurfaces are contained in $P$, so only finitely many of them meet a small neighborhood of a given point of $\partial U$.
Since $\partial U$ is compact, there are finitely many of them, $Z_1,\dots,Z_e$.

Choose a holomorphic function $f\not\equiv0$ on $Y$ that vanishes on $Z_1,\dots,Z_e$ and at all points where $\pi$ is not locally biholomorphic.
By \cref{lem:inverse}\ref{it:inv-poles}, applied to one irreducible component of each $Z_i\cap X$, on which the pole orders along $Z_i$ can be determined, there is an integer $N\ge1$ such that all functions $f^{Nm_j}b_{j,l}$ are holomorphic near $\overline U$.
There is a constant $C$ with
\begin{equation}\label{eq:cleared}
\lvert f^{Nm_j}b_{j,l}\rvert\le C^{m_j}\quad\text{on }\overline U\text{ for all }j,l.
\end{equation}
Indeed, let $x_0\in\partial U$, and take a neighborhood of $x_0$ in which every component of $P$ passes through $x_0$.
In this neighborhood, the functions $f^{Nm_j}b_{j,l}$ are holomorphic, because a pole of $b_{j,l}$ in it lies on one of the $Z_i$.
Bounds as in \eqref{eq:cleared} hold near points outside $P$ by \cref{lem:inverse}\ref{it:inv-bounds}, and near $x_0$ by \cref{lem:discs}.
By compactness, they hold on $\partial U$, and by the maximum principle they hold on $\overline U$.

Let $q\in K$ with $f(q)\ne0$.
All data are holomorphic near $q$, since their poles in $U$ lie on $Z_1,\dots,Z_e$.
Dividing \eqref{eq:cleared} by $\lvert f\rvert^{Nm_j}$, we obtain the bounds of \cref{lem:inverse}\ref{it:inv-bounds} near $q$.
Therefore, \cref{lem:inverse}\ref{it:inv-map} applies at $q$ with this set $U$.

\emph{The maximum.}
Let $K_0$ be the set of all points of $K$ that have no neighborhood $O$ for which $K\cap O$ is contained in a countable union of analytic sets of dimension at most $n-1$, each closed in some open set.
It is closed, and $K\setminus K_0$ is contained in such a countable union.
We have to show that $K_0$ is empty.
Suppose that it is not.
Then $f$ does not vanish identically on $K_0$, since otherwise $K$ would be contained in a countable union of this kind.
Let $\psi$ be a smooth strictly plurisubharmonic function on $Y$, and let $q\in K_0$ be a point at which $\varphi=\psi+\log\lvert f\rvert$ attains its maximum on $K_0$.
Then $f(q)\ne0$.

Let $G$ be the map of \cref{lem:inverse}\ref{it:inv-map}.
For fixed $v$ close to $0$, let $x=\Theta_v(y)$ be the solution of $G(x,v)=y$ near $q$.
The map $\Theta_v$ is biholomorphic near $q$, and $\Theta_v(q)=x(v)$.
If $y\in K$, then $\Theta_v(y)\in K\cup\Sigma$, because $G(x,v)\in X$ for $x\in X\setminus\Sigma$.
We claim that $x(v)\in K_0$.
Otherwise, near $x(v)$ the set $K\cup\Sigma$ is contained in a countable union of analytic sets of dimension at most $n-1$, each closed in some open set.
Pulling back by $\Theta_v$, we see that the same holds for $K$ near $q$, which contradicts $q\in K_0$.

Hence $\varphi(x(v))\le\varphi(q)=\varphi(x(0))$ for all $v$ near $0$.
The function $\varphi$ is strictly plurisubharmonic near $q$.
By the maximum principle, $\varphi(x(v))$ is constant near $v=0$, so $x(v)$ is constant.
This contradicts the rank in \cref{lem:inverse}\ref{it:inv-map}.
\qed

\subsection{Convex sets and sequences}\label{subsec:convex}
We first show that certain sequences, among them the removed points of $X_3$, are not contained in proper analytic subsets.

\begin{lemma}\label{lem:sequence}
Let $1\le i_1<\dots<i_d$ be integers, and let $a_m=(2^{-m^{i_1}},\dots,2^{-m^{i_d}})\in\C^d$ for $m\ge2$.
If a holomorphic function near $0\in\C^d$ vanishes at $a_m$ for infinitely many $m$, then it vanishes near $0$.
\end{lemma}

\begin{proof}
We show by induction on $d$ that for every holomorphic $f\not\equiv0$ near $0$ there are $c\ne0$ and a monomial $\mu$ such that $f(a_m)/\mu(a_m)\to c$ as $m\to\infty$.
For $d=1$, take the term of lowest order of $f$.
For $d\ge2$, write $f(y,t)=t^\gamma(f_0(y)+tf_1(y,t))$ with $y\in\C^{d-1}$, $t\in\C$ and $f_0\not\equiv0$.
By induction, $f_0/\mu_0\to c\ne0$ along the sequence for a monomial $\mu_0$ in $y$.
Along the sequence, $\lvert\mu_0\rvert\ge2^{-C'm^{i_{d-1}}}$ for some constant $C'$, while $t=2^{-m^{i_d}}$, so $t/\mu_0\to0$.
Hence $f/(t^\gamma\mu_0)\to c$.
\end{proof}

\begin{proof}[Proof of \cref{thm:rank-zero}]
Suppose that there is a spray $s$ on $\C^n\setminus K$ such that some $s_x$ is not constant.
The complement of a compact convex set in $\C^n$, $n\ge2$, is connected.
By \cref{thm:compact-bound}, $K$ is contained in a countable union of analytic sets of dimension at most $n-1$, each closed in some open set.
After an affine change of coordinates, $K$ contains $0$ and the standard basis of $\C^n$.
By convexity, it contains a nonempty open subset $O$ of $\R^n$.
By Baire's theorem, one of the analytic sets contains a nonempty open subset of $O$.
A holomorphic function that vanishes on a nonempty open subset of $\R^n$ vanishes near it in $\C^n$, which is a contradiction.
Hence every $s_x$ is constant, and its value is $s_x(0_x)=x$.
\end{proof}

The set $K$ is polynomially convex by the separation of points and convex sets by real linear forms and the approximation of the exponential function by polynomials, so \cite[Corollary~1.3]{Ku24} applies to $\C^n\setminus K$.

\begin{remark}\label{rem:hyperplane}
The assumption in \cref{thm:rank-zero} is necessary.
Let $K$ be a compact convex set that is contained in a complex affine hyperplane.
We may assume that this hyperplane is $\{w=0\}$ in coordinates $(z,w)\in\C^{n-1}\times\C$.
The map
\begin{equation}\label{eq:hyperplane-spray}
\bigl((z,w),(\alpha,\beta)\bigr)\longmapsto(z+w\alpha,\,we^\beta),\qquad(\alpha,\beta)\in\C^{n-1}\times\C,
\end{equation}
fixes the points of the hyperplane and maps its complement into itself.
Hence it is a spray on $\C^n\setminus K$.
At the zero vector over $(z,w)$, its differential is multiplication by $w$, so it dominates at every point with $w\ne0$.
\end{remark}

There are also countable sets whose complement has only bundle projections as sprays.
This is the case $h=0$ of the following statement.

\begin{corollary}\label{cor:products}
Let $n\ge2$ and $0\le h\le n-2$, set $d=n-h$, and let $K\subset\C^d$ consist of $0$ and the points $(2^{-m},2^{-m^2},\dots,2^{-m^d})$, $m\ge2$.
Then $(\C^d\setminus K)\times\C^h$ is an Oka manifold, and the largest rank of $s_x$ at a vector, over all sprays $s$ on it, is $h$.
\end{corollary}

\begin{proof}
The set $K$ is a compact subset of $\R^d$, so it is polynomially convex, and $\C^d\setminus K$ is an Oka manifold by \cite[Corollary~1.3]{Ku24}.
Products of Oka manifolds are Oka manifolds \cite[Theorem~5.6.5]{Fo17}, and translations in $\C^h$ give a spray of rank $h$.
The removed set $K\times\C^h$ is a countable union of planes of dimension $h$.
Suppose that some spray had rank greater than $h$ at some vector.
By \cref{thm:rank-bound}, there would be a holomorphic function $f\not\equiv0$ near $0\in\C^n$ that vanishes on $K\times\C^h$.
By \cref{lem:sequence}, $f(\cdot,t)$ vanishes near $0$ for every $t\in\C^h$ close to $0$, which is a contradiction.
\end{proof}

\begin{remark}\label{rem:ball}
For the closed ball $K$ in $\C^n$ with $n\ge3$, the statement that every spray on $\C^n\setminus K$ is the bundle projection can also be deduced from known extension theorems.
Let $s\colon E\to\C^n\setminus K$ be a spray.
By \cite[Theorems~1.2 and~4.1(i)]{ASW16}, there is a finite set $Q\subset K$ such that $E$ extends to a holomorphic vector bundle over $\C^n\setminus Q$ and $s$ extends to a holomorphic map from this bundle to $\C^n$.
Such an extension near boundary points is used in \cite[Section~2]{AW13} to exclude domination.
Let $q\notin Q$ be a point of the sphere $\partial K$.
Solving for the center as in \eqref{eq:inverse}, we obtain points $x(v)\in K$ with $x(0)=q$.
By the maximum principle for the squared distance of $x(v)$ from the center of the ball, $x(v)$ is constant.
Thus the extended map is constant on the fiber over $q$.
This holds for all $q$ in a nonempty open subset of the sphere, so $s$ is the bundle projection by the identity theorem.
\end{remark}
\section{A jointly dominating family}\label{sec:flows}
In this section, we prove the first part of \cref{thm:rank-one} in the following form.

\begin{proposition}\label{prop:family}
For every $n\ge3$, the set $X_n$ is a domain in $\C^n$, and there are $2n-2$ sprays on $X_n$ that dominate jointly at every point.
\end{proposition}

Each spray moves the points along the orbits of one polynomial flow on $\C^n$ that fixes the removed planes.
An orbit that meets one removed point can still be used, if the motion fixes this point (\cref{fig:orbits}).

Let $n\ge3$.
We write $x=(x',x_n)$ with $x'=(x_1,\dots,x_{n-1})$, and $q_{i,m}=2^{-m^i}$ for $1\le i\le n$ and $m\ge2$.
By a \emph{pair} we mean a pair $(i,j)$ of integers with $1\le i<j\le n-1$, and we write $M=\binom{n-1}{2}$ for the number of pairs.
The sets removed in \eqref{eq:rank-one-domain} for one pair are the plane $\{x_i=x_j=0\}$ and the affine subspaces $\{x_i=q_{i,m},\,x_j=q_{j,m},\,x_n=q_{n,m}\}$ of codimension three.
The latter accumulate only at points of the plane.
Hence the union of the removed sets is closed, and $X_n$ is a domain by \cref{lem:removal}\ref{it:rem-connected}.

\subsection{The flows}\label{subsec:flows}
We first choose coordinates in which each flow is a translation, and determine the orbits that meet removed points.
Let $a\in\C^{n-1}$ be a vector whose entries are algebraically independent over $\mathbb Q$.
We set
\[
\phi_a(x')=\prod_{i<j}(a_ix_j-a_jx_i),\qquad w=x'-x_n\,\phi_a(x')\,a ,
\]
where the product is over all pairs.
The polynomial $\phi_a$ is invariant under translations by multiples of $a$.
Hence $x'=w+x_n\phi_a(w)a$, and $(x',x_n)\mapsto(w,x_n)$ is an automorphism of $\C^n$.
It fixes every point with $x_i=x_j=0$ for some pair, because $\phi_a$ vanishes there.
Changing $x_n$ while $w$ is fixed gives a flow on $\C^n$ with the velocity vector $(\phi_a(x')a,1)$.
The orbits that do not lie in the removed planes are parametrized by the set $\Omega\subset\C^{n-1}$ of all $w$ with at most one zero coordinate.

We call a pair $(i,j)$ \emph{bad} at $w\in\Omega$ if the orbit of $w$ meets one of the removed subspaces $\{x_i=q_{i,m},\,x_j=q_{j,m},\,x_n=q_{n,m}\}$.
To describe the bad pairs, set
\[
u=a_iw_j-a_jw_i,\qquad \phi_a(w)=u\,\varrho(w),\qquad u_m=a_iq_{j,m}-a_jq_{i,m}.
\]
On the orbit of $w$, we have $a_ix_j-a_jx_i=u$ and $x_j=w_j+x_nu\varrho a_j$.
Hence $(i,j)$ is bad at $w$ if and only if, for some $m\ge2$,
\begin{equation}\label{eq:bad}
u=u_m\qquad\text{and}\qquad w_j=q_{j,m}-a_jq_{n,m}u_m\varrho(w).
\end{equation}
The numbers $u_m$ are nonzero and distinct by the choice of $a$, and they tend to zero.
In particular, $m$ is determined by $w$, so the orbit meets the subspaces of one pair at most once, at $x_n=q_{n,m}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,font=\small]
\foreach \s/\t in {0/{no bad pair},4.6/{one bad pair},9.2/{two bad pairs}}{
 \draw (\s,0) rectangle (\s+3.6,2.2);
 \node at (\s+1.8,-0.35) {\t};}
\fill (1,1) circle (1.8pt) node[below] {$x_n$};
\draw[->] (1.1,1.05) -- (2.6,1.75);
\draw[->] (1.1,0.98) -- (2.8,0.55);
\draw[->] (0.95,1.1) -- (0.5,1.8);
\draw (6.6,1.1) circle (2pt) node[right] {$q_{n,m}$};
\fill (5.6,1.1) circle (1.8pt) node[left] {$x_n$};
\draw[->] (5.6,1.2) arc (174:30:1);
\draw[->] (5.6,1.0) arc (186:330:1);
\draw (10.4,1.5) circle (2pt) node[above] {$q_{n,m}$};
\draw (11.8,1.4) circle (2pt) node[above] {$q_{n,m'}$};
\fill (11,0.7) circle (1.8pt) node[below] {$x_n$};
\end{tikzpicture}
\caption{The plane of the coordinate $x_n$ on one orbit (schematic). If no pair is bad, then $x_n$ can move to every value. If one pair is bad, then $x_n-q_{n,m}$ can be multiplied by every nonzero number, where $q_{n,m}$ is the removed value. If two or more pairs are bad, then $x_n$ is fixed.}
\label{fig:orbits}
\end{figure}

\subsection{One bad pair}\label{subsec:one-pair}
Fix a pair $(i,j)$.
We construct bundles over $\Omega$ whose vectors are the motions that the pair $(i,j)$ allows.

\begin{lemma}\label{lem:pair-bundles}
Let $a$, $\Omega$ and the pair $(i,j)$ be as above.
There are holomorphic vector bundles $E_{ij}$ of rank two and $\widetilde E_{ij}$ of rank three over $\Omega$ and holomorphic maps $\ell_{ij}\colon E_{ij}\to\C$ and $(\theta,\tau)\colon\widetilde E_{ij}\to\C^2$ that are linear on the fibers and have the following properties.
If $(i,j)$ is not bad at $w$, then $\ell_{ij}\ne0$ on the fiber over $w$, and $(\theta,\tau)$ maps the fiber over $w$ onto $\C^2$.
If the orbit of $w$ meets a removed subspace of the pair at $x_n=q_{n,m}$, then $\ell_{ij}=0$ on the fiber over $w$, and $(\theta,\tau)$ maps the fiber over $w$ onto the line $\{\tau=-q_{n,m}\theta\}$.
\end{lemma}

\begin{proof}
We describe the bad points by the zeros of a row of two functions on one open set and glue with a nonvanishing row on another.

Since $a_iw_j=a_jw_i$ for $u=0$, the open sets
\[
\Omega_1=\{u\ne0\},\qquad \Omega_2=\{\lvert w_j\rvert>C\lvert u\rvert(1+\lvert\varrho\rvert)\}
\]
cover $\{w\in\C^{n-1}:(w_i,w_j)\ne(0,0)\}$, which contains $\Omega$.
Since $q_{j,m}/q_{i,m}\to0$, the quotients $q_{j,m}/u_m$ are bounded.
Hence for large $C$ no point that satisfies \eqref{eq:bad} lies in $\Omega_2$.
We fix such a constant $C$.
By the theorems of Weierstrass and Mittag-Leffler on $\C\setminus\{0\}$, there are holomorphic functions $f_1,f_2,f_3$ of $u\ne0$ such that $f_1$ vanishes exactly at the points $u_m$, and
\[
f_2(u_m)=q_{j,m},\qquad f_3(u_m)=q_{n,m}\qquad(m\ge2).
\]
By \eqref{eq:bad}, the row
\[
\ell=\bigl(f_1(u),\;w_j-f_2(u)+a_jf_3(u)u\varrho\bigr)
\]
on $\Omega_1$ vanishes exactly at the points at which $(i,j)$ is bad.

The set $\Omega_1\cap\Omega_2$ is the set of all points of the Stein domain $\{uw_j\ne0\}$ at which the plurisubharmonic function $\log\lvert u\rvert+\log(1+\lvert\varrho\rvert)-\log\lvert w_j\rvert$ is less than $-\log C$.
Hence it is Stein.
The row $\ell$ has no zeros on it, so by Cartan's Theorem~B there are holomorphic functions $c_1,c_2$ on it with $\ell_1c_1+\ell_2c_2=1$.
Then the matrix
\[
A=\begin{pmatrix}\ell_1&\ell_2\\-c_2&c_1\end{pmatrix}
\]
is invertible.
Let $E_{ij}$ be the bundle with the fiber coordinates $t\in\C^2$ over $\Omega_1$ and $t'\in\C^2$ over $\Omega_2$ and the transition $t'=At$.
The functional $\ell_{ij}$ that is $\ell t$ over $\Omega_1$ and the first coordinate $t'_1$ over $\Omega_2$ is well defined.
It vanishes on a fiber if and only if $(i,j)$ is bad at the base point.

Let $\widetilde E_{ij}$ be the bundle with the fiber coordinates $(\theta,t)$ over $\Omega_1$ and $(\theta,t')$ over $\Omega_2$ and the transition
\[
(\theta,t)\longmapsto\bigl(\theta,\;At-(f_3(u)\theta,0)^{\mathsf T}\bigr).
\]
The function $\tau$ that is $\ell t-f_3(u)\theta$ over $\Omega_1$ and $t'_1$ over $\Omega_2$ is well defined.
If $(i,j)$ is not bad at $w$, then $(\theta,\tau)$ is onto $\C^2$ on the fiber.
If the orbit of $w$ meets a removed subspace at $x_n=q_{n,m}$, then $w\in\Omega_1$, $\ell=0$ and $f_3(u)=q_{n,m}$, so $\tau=-q_{n,m}\theta$.
\end{proof}

\subsection{The sprays}\label{subsec:sprays}
We combine the constraints of all pairs.
Consider the bundle
\begin{equation}\label{eq:sum-bundle}
\bigoplus_{(i,j)}\Bigl(\widetilde E_{ij}\otimes\bigotimes_{(k,l)\ne(i,j)}E_{kl}\Bigr)
\end{equation}
over $\Omega$, whose rank is $3M2^{M-1}$.
On each summand, take the tensor product of the map $(\theta,\tau)$ of $\widetilde E_{ij}$ and the functionals $\ell_{kl}$ of the other factors.
The sum of these maps is a map $(\theta,\tau)$ from \eqref{eq:sum-bundle} to $\C^2$.
By \cref{lem:pair-bundles}, its image on the fiber over $w$ is $\C^2$ if no pair is bad at $w$, and the line $\{\tau=-q_{n,m}\theta\}$ if exactly one pair is bad at $w$ and its removed subspace is met at $x_n=q_{n,m}$.
If two or more pairs are bad, then every summand contains a factor that vanishes, and the image is zero.

Pull this bundle back to $X_n$ by the map $x\mapsto w$, and let a vector over $x$ with the image $(\theta,\tau)$ move $x$ along its orbit such that $w$ is fixed and $x_n$ is replaced by
\begin{equation}\label{eq:motion}
x_n+\chi(\theta)(x_n\theta+\tau),\qquad\chi(\theta)=\frac{e^\theta-1}{\theta},\quad\chi(0)=1.
\end{equation}
We show that the new point lies in $X_n$.
If no pair is bad, then the orbit does not meet the removed set. If two or more pairs are bad, then the point is fixed.
If exactly one pair is bad, then $\tau=-q_{n,m}\theta$, and the new coordinate is
\[
q_{n,m}+e^\theta(x_n-q_{n,m}).
\]
It is different from $q_{n,m}$, because $x_n\ne q_{n,m}$ for $x\in X_n$.
Hence \eqref{eq:motion} defines a spray on $X_n$, which we denote by $s^a$.

The derivative of \eqref{eq:motion} at the zero vector is $x_n\,d\theta+d\tau$.
It is nonzero if no pair is bad, and it is $(x_n-q_{n,m})\,d\theta\ne0$ if exactly one pair is bad.
Therefore,
\begin{equation}\label{eq:velocity}
\text{if at most one pair is bad at }w,\text{ then the image of }d(s^a_x)_{0_x}\text{ is }\C\cdot(\phi_a(x')a,1).
\end{equation}

\subsection{Joint domination}\label{subsec:joint}
Choose $2n-2$ vectors $a\in\C^{n-1}$ whose $2(n-1)^2$ entries together are algebraically independent over $\mathbb Q$.
We show that the $2n-2$ sprays $s^a$ dominate jointly at every point of $X_n$ by counting transcendence degrees.

Suppose that they do not dominate jointly at some $x\in X_n$.
Then there is $(\mu,\eta)\in\C^{n-1}\times\C$, $(\mu,\eta)\ne0$, such that the linear form $(y',y_n)\mapsto\mu\cdot y'+\eta y_n$ vanishes on the images of all $d(s^a_x)_{0_x}$.
We may assume that one of the entries of $(\mu,\eta)$ is one.
By \eqref{eq:velocity}, each of the vectors $a$ satisfies one of the following conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{it:case-one} We have $\phi_a(x')=0$ or $\phi_a(x')\,\mu\cdot a+\eta=0$.
\item\label{it:case-two} We have $\phi_a(x')\ne0$, and at least two pairs are bad at the point $w$ that belongs to $x$ and $a$.
\end{enumerate}

Condition \ref{it:case-one} says that the product of two polynomials in $a$ over the field $\mathbb Q(x',\mu,\eta)$ vanishes, and neither of them is identically zero.
Indeed, $\phi_a(x')$ is a product of nonzero linear forms in $a$, since at most one coordinate of $x'$ is zero.
The polynomial $\phi_a(x')\,\mu\cdot a+\eta$ in $a$ has the constant term $\eta$, and if $\eta=0$, then $\mu\ne0$ and it is a product of nonzero polynomials.

In \ref{it:case-two}, let $(i,j)$ be a bad pair whose removed subspace is met at $x_n=q_{n,m}$.
Then
\[
x_i-q_{i,m}=(x_n-q_{n,m})\phi_a(x')a_i,\qquad x_j-q_{j,m}=(x_n-q_{n,m})\phi_a(x')a_j .
\]
These numbers are nonzero, since $x_n\ne q_{n,m}$, $\phi_a(x')\ne0$ and the entries of $a$ are nonzero.
Hence $a$ satisfies the linear equation $(x_i-q_{i,m})a_j=(x_j-q_{j,m})a_i$ over $\mathbb Q(x')$ with two nonzero coefficients.
The equations of two different pairs contain different sets of entries of $a$, so they are linearly independent.

The transcendence degree of $\mathbb Q(x',\mu,\eta)$ over $\mathbb Q$ is at most $2(n-1)$.
Over this field, the entries of each vector $a$ have transcendence degree at most $n-2$, and at most $n-3$ if $a$ satisfies \ref{it:case-two}.
If some $a$ satisfies \ref{it:case-two}, then all entries together have transcendence degree at most
\[
2(n-1)+2(n-1)(n-2)-1=2(n-1)^2-1
\]
over $\mathbb Q$, which contradicts the choice of the vectors.

It remains to consider the case that all vectors $a$ satisfy \ref{it:case-one}.
Let $x_i$ be a nonzero coordinate of $x'$.
The polynomial $\phi_a$ is homogeneous of degree $M$, so \ref{it:case-one} still holds if $x'$ is replaced by $x'/x_i$ and $\mu$ by $x_i^M\mu$.
After we divide the new vector $(\mu,\eta)$ by one of its nonzero entries, the field generated by the new $x'$, $\mu$ and $\eta$ has transcendence degree at most $2(n-1)-1$.
Again, the total is at most $2(n-1)^2-1$, which is a contradiction.
This proves \cref{prop:family}.
\qed
\section{Bounds for the rank and for the number of sprays}\label{sec:lower-bounds}
In this section, we complete the proof of \cref{thm:rank-one} by projecting to three coordinates and applying \cref{thm:rank-bound}.
Then we study the number of sprays that are needed on $X_n$ (\cref{tab:numbers}).

\begin{theorem}\label{thm:number}
Let $n\ge3$.
\begin{enumerate}
\item\label{it:number-point} The least number of sprays on $X_n$ that dominate jointly at a given point is $n$.
\item\label{it:number-compact} There is a compact subset of $X_n$ such that any $n$ sprays on $X_n$ fail to dominate jointly at some point of it.
\end{enumerate}
Hence the least number of sprays on $X_n$ that dominate jointly at every point lies between $n+1$ and $2n-2$, and it is four for $n=3$.
\end{theorem}

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Sprays that dominate jointly & Least number, $n\ge3$ & $n=3$\\
\midrule
at a given point of $X_n$ & $n$ & $3$\\
on the compact set of \ref{it:number-compact} & from $n+1$ to $2n-2$ & $4$\\
on $X_n$ & from $n+1$ to $2n-2$ & $4$\\
\bottomrule
\end{tabular}
\par\vspace{8pt}
\caption{The number of sprays needed on the domain $X_n$.}\label{tab:numbers}
\end{table}

The last statement follows from \ref{it:number-compact} and \cref{prop:family}.
For the proof of \ref{it:number-compact}, we extend the line fields given by $n$ sprays from a Hartogs figure to a removed point.

\subsection{The rank}\label{subsec:rank}
We first treat the projections to three coordinates.
Let $1\le i<j\le n-1$, and let $X_{ij}$ be the complement in $\C^3$ of the line $\{y_1=y_2=0\}$ and the points
\[
Q_m=(2^{-m^i},2^{-m^j},2^{-m^n}),\qquad m\ge2.
\]
The removed set is closed and is contained in a countable union of analytic sets of dimension at most one.
If a spray on $X_{ij}$ had rank at least two at some vector, then by \cref{thm:rank-bound} with $h=1$ the points $Q_m$ with large $m$ would lie in a nowhere dense analytic subset of a neighborhood of $0$.
This contradicts \cref{lem:sequence}.
Hence every spray on $X_{ij}$ has rank at most one at every vector.

The projection $x\mapsto(x_i,x_j,x_n)$ maps $X_n$ to $X_{ij}$.
If we give each of the other coordinates $x_l$ a fixed value outside $\{0\}\cup\{2^{-m^l}:m\ge2\}$, then we obtain a section $X_{ij}\to X_n$ of this projection.
Let $s$ be a spray on $X_n$.
Restrict its bundle to the image of the section, and compose $s$ with the projection.
The result is a spray on $X_{ij}$.
Hence the components $i$, $j$ and $n$ of $s_x$ have a differential of rank at most one at every vector over a dense set of points $x\in X_n$, and therefore over all $x\in X_n$.
Any two of the $n$ components belong to such a triple.
Thus all $2\times2$ minors of the differential of $s_x$ vanish, so $s_x$ has rank at most one at every vector.
Together with \cref{prop:family}, this proves \cref{thm:rank-one}, since one spray cannot dominate at any point.

In particular, no family of fewer than $n$ sprays dominates jointly at any point.
By \cref{prop:family}, the images of the differentials at the zero vectors over a given point span $\C^n$ for $2n-2$ sprays.
Each image has dimension at most one, so $n$ of these sprays dominate jointly at the point.
This proves \cref{thm:number}\ref{it:number-point}.

\subsection{Extension of line fields}\label{subsec:splitting}
We now define the compact set and extend the directions of $n$ sprays that dominate jointly on it.
We write points of $\C^n$ as $x=(y,c)$ with $y=(x_1,x_2,x_n)\in\C^3$ and $c=(x_3,\dots,x_{n-1})\in\C^{n-3}$, and we use the domain $X_{12}\subset\C^3$ and the points $Q_m$ for the pair $(1,2)$.
Let $J\subset\C^{n-3}$ be the product of the open discs of radius $1/4$ with center $-1$ (for $n=3$, $J$ is a point), and let
\begin{align*}
D&=\{y\in\C^3:\lvert y_1\rvert<1,\ \lvert y_2+\tfrac14\rvert<1,\ \lvert y_3\rvert<1\},\\
\cH&=\{y\in D:\lvert y_1\rvert>\tfrac12\ \text{or}\ \max(\lvert y_2+\tfrac14\rvert,\lvert y_3\rvert)<\tfrac18\}.
\end{align*}
Every holomorphic function on $\cH\times J$ extends to $D\times J$ by the theorem of Hartogs.
We have $0\in D$.
The closure of $\cH\times J$ is a compact subset of $X_n$.
Indeed, on this closure, the coordinates $x_3,\dots,x_{n-1}$ are neither zero nor positive real numbers, and either $\lvert x_1\rvert\ge\frac12$ or $\lvert x_2+\frac14\rvert\le\frac18$, while the points removed for the pair $(1,2)$ satisfy $x_1=x_2=0$ or $0<x_1\le\frac14$ and $x_2>0$.
Moreover, $X_{12}\times J\subset X_n$.

Suppose that $n$ sprays on $X_n$ dominate jointly at every point of this closure.
We derive a contradiction, which proves \cref{thm:number}\ref{it:number-compact}.
By \cref{thm:rank-one}, the images of the differentials at the zero vectors are $n$ holomorphic line bundles over $\cH\times J$ whose direct sum is the trivial bundle $\C^n$.
The corresponding projections $\Pi_1,\dots,\Pi_n$ are holomorphic matrix functions on $\cH\times J$.
They extend to $D\times J$, and the extensions are projections of trace one with sum $\mathrm{id}$.

Fix $c_0\in J$.
Since the sum is $\mathrm{id}$, there are $\Pi=\Pi_i$ and a vector $e\in\C^n$ such that the first component of $\Pi(0,c_0)e$ is nonzero.
Let $s$ be the spray that belongs to $\Pi$.
For $b\in\cH\times J$, the image of a small neighborhood of $0_b$ under $s_b$ is a smooth complex curve through $b$ with the tangent line $\Pi(b)\C^n$, because $s_b$ has rank one near $0_b$.
For small $u\in\C^n$ there is a unique point $\Psi(b,u)$ on this curve near $b$ with
\begin{equation}\label{eq:curve}
\Pi(b)(\Psi(b,u)-b)=\Pi(b)u .
\end{equation}
The map $\Psi$ is holomorphic in $(b,u)$ near $u=0$, and $\Psi(b,0)=b$.
Indeed, near a given point of $\cH\times J$ there is a holomorphic section $\xi_0$ of $E$ whose image under the differential of $s_b$ at $0_b$ is not zero.
Then the curve is parametrized by $t\mapsto s_b(t\xi_0(b))$, and \eqref{eq:curve} can be solved for $t$ by the implicit function theorem.
Since the curve is tangent to $\Pi(b)\C^n$ at $b$, we have
\begin{equation}\label{eq:curve-derivative}
\partial_u\Psi(b,0)=\Pi(b),\qquad\Psi(b,u)=\Psi(b,\Pi(b)u),
\end{equation}
and for $\xi\in E_b$ close to $0_b$,
\begin{equation}\label{eq:curve-spray}
s_b(\xi)=\Psi(b,s_b(\xi)-b).
\end{equation}

The Taylor coefficients of $\Psi$ in $u$ extend to $D\times J$.
By Cauchy's estimates on compact subsets of $\cH\times J$ and the maximum principle in $y_1$ on discs $\{\lvert y_1\rvert\le\rho\}$ with $\frac12<\rho<1$, the extended coefficients of order $m$ are bounded by $C^m$, locally uniformly on $D\times J$.
Hence $\Psi$ extends to a holomorphic map near $D\times J\times\{0\}$.
By the identity theorem for the Taylor coefficients, \eqref{eq:curve-derivative} holds for all $b\in D\times J$, and \eqref{eq:curve-spray} holds for all $b\in(D\cap X_{12})\times J$ and $\xi\in E_b$ close to $0_b$, because $(D\cap X_{12})\times J$ is connected by \cref{lem:removal}\ref{it:rem-connected}.

We restrict to $c=c_0$ and the coordinates $y$.
For $y\in D$ near $0$, the first component of $\Pi(y,c_0)e$ is nonzero.
By \eqref{eq:curve-derivative}, this vector is the derivative of $t\mapsto\Psi((y,c_0),te)$ at $t=0$.
Hence the displacement $\zeta$ of the first coordinate can be used as a parameter on this curve in place of $t$.
The coordinates $x_1$, $x_2$ and $x_n$ of the curve give a holomorphic map $\gamma(y,\zeta)$ from a neighborhood of $(0,0)$ in $\C^3\times\C$ to $\C^3$ with
\begin{equation}\label{eq:gamma}
\gamma(y,0)=y,\qquad\gamma_1(y,\zeta)=y_1+\zeta .
\end{equation}
Let $\sigma$ be the spray on $X_{12}$ whose value $\sigma_y(\xi)$ is given by the coordinates $x_1,x_2,x_n$ of $s_{(y,c_0)}(\xi)$.
For $y\in X_{12}$ near $0$ and $\xi$ close to the zero vector,
\begin{equation}\label{eq:sigma}
\sigma_y(\xi)=\gamma\bigl(y,\sigma_{y,1}(\xi)-y_1\bigr),
\end{equation}
where $\sigma_{y,1}$ is the first component.
Indeed, with $b=(y,c_0)$ and $u=s_b(\xi)-b$, the vector $\Pi(b)u$ is a multiple $t\,\Pi(b)e$, because $\Pi(b)$ has rank one.
By \eqref{eq:curve-spray} and \eqref{eq:curve-derivative}, $s_b(\xi)=\Psi(b,\Pi(b)u)=\Psi(b,te)$.

\subsection{Inverse curves}\label{subsec:curves}
We now solve for the centers of the curves that pass through the points $Q_m$.
The differential of $\sigma_{y,1}$ at the zero vector is nonzero for some $y\in X_{12}$.
Otherwise the first row of $\Pi(y,c_0)$ would vanish for $y\in\cH$, and hence for $y=0$.
We apply \cref{lem:inverse} to the spray $\sigma$ on $X_{12}\subset\C^3$ with $W=\C^3$, $\pi=\mathrm{id}$, $k=1$ and the first component in \cref{lem:inverse}\ref{it:inv-rows}.
Let $P$ and $\Sigma$ be the resulting subsets of $X_{12}$.

By \cref{lem:removal}\ref{it:rem-sets}, the closure of $P$ in $\C^3$ is a hypersurface.
By \cref{lem:sequence}, it contains $Q_m$ only for finitely many $m$.
For all other $m$, the data are holomorphic near $Q_m$ outside $Q_m$, and by \cref{lem:removal}\ref{it:rem-functions} they extend to $Q_m$ with the bounds of \cref{lem:inverse}\ref{it:inv-bounds}.
Let $G^m$ be a map as in \cref{lem:inverse}\ref{it:inv-map} at $q=Q_m$.
By \cref{lem:inverse}\ref{it:inv-rows}, the first component $G^m_1$ satisfies $\partial_vG^m_1(Q_m,0)\ne0$.
If $m$ is large, then
\begin{equation}\label{eq:G-gamma}
G^m(y,v)=\gamma\bigl(y,G^m_1(y,v)-y_1\bigr)
\end{equation}
for $(y,v)$ near $(Q_m,0)$.
Indeed, for $y\in X_{12}\setminus\Sigma$ and $v$ close to $0$, depending on $y$, this follows from \eqref{eq:sigma}, since $G^m(y,v)=\sigma_y(gv)$ with a linear map $g$.
Both sides are holomorphic near $(Q_m,0)$, so by the identity theorem, first in $v$ and then in $y$, they agree there.

By \eqref{eq:gamma}, there are $\varepsilon>0$ and a holomorphic map $\beta(y,\zeta)$, defined for $\lvert y\rvert<\varepsilon$ and $\lvert\zeta\rvert<\varepsilon$, with
\[
\gamma(\beta(y,\zeta),\zeta)=y,\qquad\beta(y,0)=y,\qquad\beta_1(y,\zeta)=y_1-\zeta,
\]
and $\beta(\cdot,\zeta)$ is locally biholomorphic for every $\zeta$.
We claim that, for all large $m$,
\begin{equation}\label{eq:in-sigma}
\beta(Q_m,\zeta)\in\Sigma\quad\text{whenever }\lvert\zeta\rvert<\varepsilon\text{ and }\beta(Q_m,\zeta)\in X_{12}.
\end{equation}
Fix $m$, let $\zeta\ne0$ be small, depending on $m$, and let $y=\beta(Q_m,\zeta)$.
Since $\partial_vG^m_1(Q_m,0)\ne0$, there is $v$ close to $0$ with $G^m_1(y,v)-y_1=\zeta$.
By \eqref{eq:G-gamma}, $G^m(y,v)=\gamma(y,\zeta)=Q_m$.
Hence $y$ is the solution of \eqref{eq:inverse} for this $v$, and $y$ lies in $\Sigma$ or outside $X_{12}$.
Since $y\ne Q_m$ and $Q_m$ is an isolated point of the removed set, we have $y\in\Sigma$.
Thus \eqref{eq:in-sigma} holds for small $\zeta\ne0$.
The set of all $\zeta$ with $\lvert\zeta\rvert<\varepsilon$ and $\beta(Q_m,\zeta)\notin X_{12}$ is closed in the disc, and it is countable, because the first coordinate of $\beta(Q_m,\zeta)$ is $2^{-m}-\zeta$, and that of a removed point is $0$ or $2^{-m'}$ with $m'\ge2$.
Its complement in the disc is therefore connected, and the preimage of $\Sigma$ is an analytic subset of this complement with nonempty interior.
This proves \eqref{eq:in-sigma}.

Fix a real number $\zeta_0$ with $0<\zeta_0<\varepsilon$.
The point $\beta(0,\zeta_0)$ and, for large $m$, the points $\beta(Q_m,\zeta_0)$ have negative first coordinates.
Hence they belong to $X_{12}$, and the latter points lie in $\Sigma$ by \eqref{eq:in-sigma}.
They converge to $\beta(0,\zeta_0)$.
The preimage of $\Sigma$ under the local biholomorphism $\beta(\cdot,\zeta_0)$ is a proper analytic subset of a neighborhood of $0$, and it contains $Q_m$ for all large $m$.
This contradicts \cref{lem:sequence}.
Hence no $n$ sprays on $X_n$ dominate jointly at every point of the closure of $\cH\times J$.
\qed
\section{Questions}\label{sec:questions}
By \cref{thm:number}, the least number of sprays that dominate jointly at every point of $X_n$ lies between $n+1$ and $2n-2$.
These bounds agree only for $n=3$.
\begin{question}\label{q:minimum}
For $n\ge4$, what is the least number of sprays on $X_n$ that dominate jointly at every point?
\end{question}
By \cref{thm:rank-zero,rem:hyperplane}, the complement of a compact convex set in $\C^n$, $n\ge2$, has a spray other than the bundle projection if and only if the set is contained in a complex affine hyperplane.
For general compact sets, \cref{thm:compact-bound} gives only a necessary condition.
\begin{question}\label{q:compact}
For which compact sets $K\subset\C^n$, $n\ge2$, with connected complement is there a spray on $\C^n\setminus K$ that is not the bundle projection?
\end{question}


\begin{thebibliography}{99}
\bibitem{ASW16} R. B. Andrist, N. Shcherbina and E. F. Wold, \emph{The Hartogs extension theorem for holomorphic vector bundles and sprays}, Ark. Mat. 54 (2016), no.~2, 299--319.
\bibitem{AW13} R. B. Andrist and E. F. Wold, \emph{The complement of the closed unit ball in $\mathbb{C}^3$ is not subelliptic}, arXiv:1303.1804v1.
\bibitem{Fo02} F. Forstneri\v{c}, \emph{The Oka principle for sections of subelliptic submersions}, Math. Z. 241 (2002), no.~3, 527--551.
\bibitem{Fo06} F. Forstneri\v{c}, \emph{Runge approximation on convex sets implies the Oka property}, Ann. of Math. (2) 163 (2006), no.~2, 689--707.
\bibitem{Fo13} F. Forstneri\v{c}, \emph{Oka manifolds: From Oka to Stein and back}, Ann. Fac. Sci. Toulouse Math. (6) 22 (2013), no.~4, 747--809.
\bibitem{Fo17} F. Forstneri\v{c}, \emph{Stein Manifolds and Holomorphic Mappings: The Homotopy Principle in Complex Analysis}, 2nd ed., Springer, Cham, 2017.
\bibitem{FL26} F. Forstneri\v{c} and F. L\'arusson, \emph{Every projective Oka manifold is elliptic}, Math. Res. Lett. 33 (2026), no.~1, 297--312; numbers refer to arXiv:2502.20028v6.
\bibitem{Gr89} M. Gromov, \emph{Oka's principle for holomorphic sections of elliptic bundles}, J. Amer. Math. Soc. 2 (1989), no.~4, 851--897.
\bibitem{KS67} J. Kajiwara and E. Sakai, \emph{Generalization of Levi--Oka's theorem concerning meromorphic functions}, Nagoya Math. J. 29 (1967), 75--84.
\bibitem{KZ24} S. Kaliman and M. Zaidenberg, \emph{Gromov ellipticity and subellipticity}, Forum Math. 36 (2024), no.~2, 373--376; numbers refer to arXiv:2301.03058v1.
\bibitem{Ku20} Y. Kusakabe, \emph{Oka complements of countable sets and nonelliptic Oka manifolds}, Proc. Amer. Math. Soc. 148 (2020), no.~3, 1233--1238; numbers refer to arXiv:1907.12024v1.
\bibitem{Ku24} Y. Kusakabe, \emph{Oka properties of complements of holomorphically convex sets}, Ann. of Math. (2) 199 (2024), no.~2, 899--917; numbers refer to arXiv:2005.08247v2.
\bibitem{Ku26} Y. Kusakabe, \emph{Every Gromov elliptic domain is meromorphically pseudoconvex}, arXiv:2610.20574v1.
\bibitem{KM26} Y. Kusakabe and S. Matsumura, \emph{Atiyah classes and ellipticity of Oka manifolds}, arXiv:2610.12175v1.
\end{thebibliography}
\end{document}